\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\rk}{\mathsf{r}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\F}{\mathcal{F}}
\DeclareMathOperator{\ord}{ord}

\title{A note on the number of minimal zero-sum sequences over finite abelian groups}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\author{Yang Zhao}
\address{School of Mathematical Sciences, Tiangong University, Tianjin, 300387, P.R. China}
\email{Zhyang202412@163.com}
\date{}
\subjclass[2020]{Primary 11B50; Secondary 20K01}

\keywords{Minimal zero-sum sequences, finite abelian groups, group rank, block monoids, group algebras}

\begin{document}

\begin{abstract}
For a finite abelian group $G$, let $\A(G)$ denote the set of minimal zero-sum sequences over $G$.
In 2003, Turner, Finklea and Moore propose the conjecture: for any pair finite abelian groups G and H of the same order, if $\rk(G)\le\rk(H)$ then $|\A(G)|\ge|\A(H)|$. In the current note, we disprove this conjecture.
In fact, for every integer $d\ge1$, $|\A(H)|/|\A(G)|$ can be arbitrarily large among groups of the same order with $\rk(H)-\rk(G)=d$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a finite abelian group.
A sequence $g_1\cdot \ldots \cdot g_\ell$ over $G$ is zero-sum if $g_1+\cdots+g_\ell=0$.
The set $\B(G)$ of all zero-sum sequences over $G$ forms a monoid under concatenation.
The monoid $\B(G)$ is a basic object of zero-sum theory in additive combinatorics~\cite[Sections~1 and~2]{gg}.
In the theory of non-unique factorizations, $\B(G)$ describes the sets of factorization lengths in Krull monoids with class group $G$ and a prime divisor in each class~\cite{ggz26,ghk06}.
The set $\A(G)$ consists of the irreducible elements of $\B(G)$, also called minimal zero-sum sequences.
Thus $S\in\A(G)$ if and only if $S$ is a nonempty zero-sum sequence and there are no nonempty $T,U\in\B(G)$ such that $S=TU$.
These sequences play a central role in zero-sum theory much as primes do in number theory.

Determining the Davenport constant is one of the central problems in zero-sum theory, and a sharp upper bound for the lengths of sequences in $\A(G)$ solves it since $\mathsf D(G)=\max\{|S|:S\in\A(G)\}$~\cite[Section~2]{gg}.
Work on the structure of $\A(G)$ has focused on long sequences, including those of length $\mathsf D(G)$ over groups of rank two~\cite{gg99,ggg10}.
We study $|\A(G)|$ and, when $G$ is a $p$-group, use the group algebra $\mathbb F_p[G]$ to bound the lengths of minimal zero-sum sequences and hence their number.

\emph{How does the number $|\A(G)|$ of minimal zero-sum sequences vary as $G$ ranges over the abelian groups of a prescribed order?}

The 2003 technical report by Turner, Finklea and Moore~\cite{tfm} states the comparison by rank under the name F--T conjecture.
The rank $\rk(G)$ is the minimum number of generators of $G$.
In 2005 Finklea, Moore, Ponomarenko and Turner~\cite[Theorems~1 and~7]{fmpt05} determined the number of minimal zero-sum sequences of each length over $C_2^r$ for every $r\ge1$.
They stated the conjecture in the following form~\cite[Conjecture~25]{fmpt05}.

\begin{conjecture}\label{con:rank}
\textup{[Finklea, Moore, Ponomarenko and Turner, 2005]}
Let $G$ and $H$ be finite abelian groups of the same order.
If $\rk(G)\le\rk(H)$, then $|\A(G)|\ge|\A(H)|$.
\end{conjecture}

Ordaz and Quiroz~\cite[Conjecture~2]{oq} attributed Conjecture~\ref{con:rank} to Ponomarenko in 2006.
Several authors have studied the counting problem for particular groups.
In 2008 Finklea, Moore, Ponomarenko and Turner~\cite[Tables~2 and~3]{fmpt08} listed $|\A(G)|$ for cyclic groups $C_n$ with $n\le60$ and for $C_m\oplus C_n$ with $2\le m,n\le7$.
Cziszter, Domokos and Geroldinger~\cite[Corollary~3.17]{cdg} determined the number of sequences in $\A(C_n)$ of each length $\ell$ with $\lfloor n/2\rfloor+2\le\ell\le n$ for $n\ge3$.
By Finklea, Moore, Ponomarenko and Turner~\cite[Theorem~1]{fmpt08}, $|\A(G)|$ also counts the canonical generators of $\mathbb C[x_g:g\in G]^G$ under translations of the variable indices.

For groups $G,H$ of the same order, Conjecture~\ref{con:rank} asserts that
\[
  \frac{|\A(H)|}{|\A(G)|}\le1, \qquad\text{if }\rk(G)\le\rk(H).
\]
If Conjecture~\ref{con:rank} held, then among groups of the same order $|\A(G)|$ would depend only on $\rk(G)$, since at equal ranks the inequality would hold in both directions.
We construct counterexamples both for equal ranks and for unequal ranks, the first such examples to our knowledge.
Our main result shows that for every $d\ge1$ there are groups of the same order with $\rk(G)=\rk(H)-d$ for which \mbox{$|\A(H)|/|\A(G)|$ can be arbitrarily large}.

\begin{theorem}\label{thm:families}
Let $p$ be a prime and let $d\ge1$ be an integer.
For integers $r\ge3$ and $t\ge2$ such that $b=r(t-1)-d+1\ge2$, let
\[
 G=C_{p^t}^{r},\qquad H=C_p^{r+d-1}\oplus C_{p^b}.
\]
Then $|G|=|H|=p^{rt}$, $\rk(G)=r$ and $\rk(H)=r+d$.
For each $r\ge3$ the ratio $|\A(H)|/|\A(G)|$ tends to infinity as $t\to\infty$, and for each $t\ge2$ it tends to infinity as $r\to\infty$.
\end{theorem}

For every integer $r\ge3$, the ratio $|\A(H)|/|\A(G)|$ can be arbitrarily large even among groups of the same order and rank $r$, which can be seen in Proposition~\ref{prop:all-orders}.

Section~\ref{sec:count} establishes the counting and length bounds.
In Section~\ref{sec:families} we prove Theorem~\ref{thm:families} and Proposition~\ref{prop:all-orders}, determine the smallest order at which the conjecture fails, and construct an explicit counterexample with unequal ranks.

\section{Sequence notation and counting bounds}\label{sec:count}

A nontrivial finite abelian group $G$ has an invariant factor decomposition $G\cong C_{n_1}\oplus\cdots\oplus C_{n_r}$, where $1<n_1\mid\cdots\mid n_r$.
Then $\rk(G)=r$ and $\exp(G)=n_r$.
We set $\rk(\{0\})=0$.

Let $\F(G)$ denote the free abelian monoid of sequences over $G$ under concatenation.
For $g_1,\ldots,g_\ell\in G$, let $S=g_1\cdot \ldots \cdot g_\ell\in\F(G)$ denote the sequence with these terms.
Equivalently, $S=\prod_{g\in G}g^{\mathsf v_g(S)}$, where $\mathsf v_g(S)$ is the multiplicity of $g$ in $S$.
The identity $1\in\F(G)$ is the empty sequence.
For $S,T\in\F(G)$, the sequence $ST$ satisfies $\mathsf v_g(ST)=\mathsf v_g(S)+\mathsf v_g(T)$ for every $g\in G$.
The notation $T\mid S$ means that $T$ is a subsequence of $S$, or equivalently that $\mathsf v_g(T)\le\mathsf v_g(S)$ for every $g\in G$.
The length and sum of $S$ are
\[
 |S|=\sum_{g\in G}\mathsf v_g(S)=\ell,\qquad
 \sigma(S)=\sum_{g\in G}\mathsf v_g(S)g=g_1+\cdots+g_\ell.
\]
For $T\mid S$, the quotient sequence $ST^{-1}$ is determined by $\mathsf v_g(ST^{-1})=\mathsf v_g(S)-\mathsf v_g(T)$ for every $g\in G$.

A sequence $S$ is zero-sum free if $\sigma(T)\ne0$ for every nonempty $T\mid S$.
The block monoid $\B(G)=\{S\in\F(G):\sigma(S)=0\}$ consists of the zero-sum sequences.
Every nonempty $S\in\B(G)$ has a minimal zero-sum subsequence $T$.
Since $\sigma(ST^{-1})=0$ and $|ST^{-1}|<|S|$, induction on $|S|$ yields $S=T_1\cdot \ldots \cdot T_k$ with $T_1,\ldots,T_k\in\A(G)$.
If $S\in\A(G)$, its only nonempty zero-sum subsequence is $S$ itself.
Hence every generating set of $\B(G)$ contains $S$, and $\A(G)$ is the unique minimal generating set of $\B(G)$.

The block monoid $\B(G)$ is also used to study factorizations in Krull monoids with class group $G$ and a prime divisor in each class.
In a ring of algebraic integers, the classes of the prime ideals in the factorization of a nonzero principal integral ideal $(a)$ form a zero-sum sequence.
If $a$ is irreducible, this sequence is minimal zero-sum.
See~\cite[Section~1]{gg}.

For an upper bound on $|\A(G)|$, we count ordered tuples of each possible length.

\begin{lemma}\label{lem:count}
Let $G$ be a finite abelian group with $|G|\ge 2$, and let $D$ be a positive integer.
If every minimal zero-sum sequence over $G$ has length at most $D$, then
\[
|\A(G)|\le \sum_{\ell=1}^{D}|G|^\ell < 2|G|^D.
\]
\end{lemma}

\begin{proof}
There are at most $|G|^\ell$ minimal zero-sum sequences of length $\ell$, since every sequence of length $\ell$ is represented by at least one of the $|G|^\ell$ ordered $\ell$-tuples of elements of $G$.
Thus $|\A(G)|\le\sum_{\ell=1}^{D}|G|^\ell$.
Since $|G|\ge 2$,
\[
\frac{1}{|G|^D}\sum_{\ell=1}^{D}|G|^\ell
=\sum_{j=0}^{D-1}|G|^{-j}<\frac{1}{1-|G|^{-1}}\le 2. \qedhere
\]
\end{proof}

The Davenport constant $\mathsf D(G)=\max\{|U|:U\in\A(G)\}$ is the greatest length of a minimal zero-sum sequence over $G$.
By Olson's theorem, every abelian $p$-group with invariant factors $n_1,\ldots,n_r$ satisfies $\mathsf D(G)=1+\sum_{i=1}^r(n_i-1)$~\cite{olson}.
For our upper bounds on $|\A(G)|$, we need only the length bound in Lemma~\ref{lem:length}.

\begin{lemma}\label{lem:length}
Let $p$ be a prime and let $G=C_{q_1}\oplus\cdots\oplus C_{q_r}$, where $r\ge1$ and each $q_i$ is a positive power of $p$.
Every zero-sum free sequence over $G$ has length at most $\sum_{i=1}^r(q_i-1)$.
Consequently, every minimal zero-sum sequence over $G$ has length at most $1+\sum_{i=1}^r(q_i-1)$.
In particular, if $q_1=\cdots=q_r=q$, then
\begin{equation}\label{eq:length}
|\A(G)|<2(q^r)^{r(q-1)+1}.
\end{equation}
\end{lemma}

\begin{proof}
We first describe a basis of the group algebra using the decomposition $G=\langle e_1\rangle\oplus\cdots\oplus\langle e_r\rangle$, where $\ord(e_i)=q_i$ for $1\le i\le r$.
Let $R=\mathbb F_p[G]=\bigoplus_{g\in G}\mathbb F_p X^g$, where $X^0=1$ and $X^gX^h=X^{g+h}$ for all $g,h\in G$.
For $1\le i\le r$, let $Y_i=1-X^{e_i}\in R$.
By~\cite{gao97}, the monomials $Y_1^{a_1}\cdots Y_r^{a_r}$ with $0\le a_i<q_i$ for all $i$ form an $\mathbb F_p$-basis of $R$.
Since $R$ has characteristic $p$ and $q_i$ is a power of $p$, we have $Y_i^{q_i}=1-X^{q_i e_i}=0$ for every $i$.

Let $\varphi:R\to\mathbb F_p$ be the homomorphism defined by $\varphi(\sum_{g\in G}c_gX^g)=\sum_{g\in G}c_g$, and let $I=\ker\varphi$.
Since $\varphi(1)=1$ and $\varphi(Y_i)=0$ for all $i$, expanding $f\in R$ in the basis of monomials in the $Y_i$ shows that $f-\varphi(f)\in(Y_1,\ldots,Y_r)$.
Hence $I=(Y_1,\ldots,Y_r)$.
If $Y_1^{a_1}\cdots Y_r^{a_r}\ne0$, then $a_i<q_i$ for every $i$ since $Y_i^{q_i}=0$, and hence $\sum_{i=1}^r a_i\le\sum_{i=1}^r(q_i-1)$.
It follows that
\begin{equation}\label{eq:ideal}
I^{1+\sum_{i=1}^r(q_i-1)}=0.
\end{equation}

For a zero-sum free sequence $g_1\cdot \ldots \cdot g_\ell$ over $G$, the length bound follows from~\eqref{eq:ideal} once we show that $I^\ell\ne0$.
Since $\varphi(1-X^{g_i})=0$ for every $i$, we have $\prod_{i=1}^{\ell}(1-X^{g_i})\in I^\ell$.
Expanding in $R$, we obtain
\[
\prod_{i=1}^{\ell}(1-X^{g_i})
=\sum_{J\subseteq\{1,\ldots,\ell\}}(-1)^{|J|}
  X^{\sum_{j\in J}g_j}.
\]
Since no nonempty subsequence has sum $0$, only $J=\varnothing$ contributes to $X^0$ in this expansion, with sign $1$.
Thus $I^\ell\ne0$ and $\ell\le\sum_{i=1}^r(q_i-1)$.

To bound the length of a minimal zero-sum sequence, let $S$ be such a sequence over $G$.
For any $g\mid S$, the sequence $Sg^{-1}$ is zero-sum free, since every nonempty subsequence of $Sg^{-1}$ is a proper subsequence of $S$.
Thus $|S|-1\le\sum_{i=1}^r(q_i-1)$.
If $q_1=\cdots=q_r=q$, then $|G|=q^r$ and $|S|\le r(q-1)+1$.
Equation~\eqref{eq:length} follows from Lemma~\ref{lem:count} with $D=r(q-1)+1$.
\end{proof}

If $e\in G$ has order $n$, each partition $n=j_1+\cdots+j_\ell$ determines a minimal zero-sum sequence $(j_1e)\cdot \ldots \cdot (j_\ell e)$ over $\langle e\rangle$~\cite[proof of Corollary~3.17]{cdg}.
For the lower bound on $|\A(G)|$, we count the partitions in which the parts greater than $1$ are distinct and at most $m$.

\begin{lemma}\label{lem:cyclic}
Let $e$ be an element of order $n$ in a finite abelian group $G$.
If an integer $m\ge 2$ satisfies
\begin{equation}\label{eq:cyclic-cond}
m<n,\qquad \frac{m(m+1)}2-1<n,
\end{equation}
then $|\A(G)|\ge 2^{m-1}$.
\end{lemma}

\begin{proof}
For each subset $J\subseteq\{2,\ldots,m\}$, we construct a zero-sum sequence $S_J$ over $\langle e\rangle$.
By \eqref{eq:cyclic-cond}, the integer $t(J)=\sum_{j\in J}j$ satisfies $t(J)\le m(m+1)/2-1<n$.
Let
\[
S_J=e^{\,n-t(J)}\prod_{j\in J}(je).
\]
Since $m<n=\ord(e)$, the elements $e,2e,\ldots,me$ are pairwise distinct.
Hence $\mathsf v_e(S_J)=n-t(J)>0$ and $\sigma(S_J)=(n-t(J)+t(J))e=ne=0$.

Next, we show that $S_J$ is minimal zero-sum.
For every nonempty proper subsequence $T\mid S_J$, we have $\sigma(T)=ce$, where $c=\mathsf v_e(T)+\sum_{j\in J}j\,\mathsf v_{je}(T)$.
The inequalities $c\ge |T|\ge1$ and $n-c\ge |S_JT^{-1}|\ge1$ imply $0<c<n=\ord(e)$.
Hence $\sigma(T)\ne0$.

The sequence $S_J$ determines $J$ by $J=\{j\in\{2,\ldots,m\}:je\mid S_J\}$.
Hence the sequences $S_J$ are distinct for the $2^{m-1}$ subsets $J$, and $|\A(G)|\ge 2^{m-1}$.
\end{proof}

\section{Counterexamples to the rank conjecture}\label{sec:families}

\begin{proof}[Proof of Theorem~\ref{thm:families}]
We first determine the orders and ranks from the direct sum decompositions.
Since $r+d-1+b=rt$, we have $|G|=|H|=p^{rt}$.
The invariant factor decompositions yield $\rk(G)=r$ and $\rk(H)=r+d$.

For the estimates of $|\A(G)|$ and $|\A(H)|$, let $D=1+r(p^t-1)$ and $m=p^{\lfloor b/2\rfloor}$.
By Lemma~\ref{lem:length}, every $S\in\A(G)$ has length at most $D$.
The subgroup $C_{p^b}\le H$ contains an element of order $p^b$.
Since $b\ge2$, we have $m\ge2$, $m<p^b$ and $m(m+1)/2-1<m^2\le p^b$.
By Lemma~\ref{lem:count} for $G$ and Lemma~\ref{lem:cyclic} for $H$,
\begin{equation}\label{eq:family-bounds}
 |\A(G)|<2p^{rtD},\qquad |\A(H)|\ge2^{m-1}.
\end{equation}
It follows that
\begin{equation}\label{eq:family-log}
 \log_2\frac{|\A(H)|}{|\A(G)|}>m-2-rtD\log_2 p.
\end{equation}

For the two limits it suffices to show that $m/(r^2tp^t)$ tends to infinity, since $D\le rp^t$.
The inequality $\lfloor b/2\rfloor\ge(r(t-1)-d)/2$ implies, for each $r\ge3$,
\[
 \frac{m}{r^2tp^t}\ge\frac{p^{-(r+d)/2}}{r^2}\,\frac{p^{(r-2)t/2}}{t}\longrightarrow\infty\qquad(t\to\infty).
\]
For each $t\ge2$ the same lower bound on $\lfloor b/2\rfloor$ implies
\[
 \frac{m}{r^2tp^t}\ge\frac{p^{-d/2}}{tp^t}\,\frac{p^{(t-1)r/2}}{r^2}\longrightarrow\infty\qquad(r\to\infty).
\]
Thus~\eqref{eq:family-log} implies $|\A(H)|/|\A(G)|\to\infty$ in both cases.
\end{proof}

For $p=2$, $t=4$, $d=1$ and $r=2s$, the construction yields $G=C_{16}^{2s}$ and $H=C_2^{2s}\oplus C_{2^{6s}}$.
These groups satisfy $|\A(G)|<|\A(H)|$ for every $s\ge4$.
Indeed, $2^{3s}\ge256s^2$ for $s\ge4$, with equality at $s=4$ and the induction step following from $8s^2\ge(s+1)^2$.
By~\eqref{eq:family-log},
\[
 \log_2\frac{|\A(H)|}{|\A(G)|}>2^{3s}-240s^2-8s-2\ge16s^2-8s-2>0.
\]

A second specialization compares groups of ranks three and four for every prime $p$.

\begin{corollary}\label{cor:uniform}
Let $p$ be a prime and let $t\ge10$ be an integer.
For $G=C_{p^{2t}}^3$ and $H=C_p^3\oplus C_{p^{6t-3}}$, we have $|G|=|H|=p^{6t}$ and $\rk(G)=3<4=\rk(H)$.
Then $|\A(G)|<|\A(H)|$.
\end{corollary}

\begin{proof}
In Theorem~\ref{thm:families}, set $r=3$ and $d=1$ and replace the parameter $t$ by $2t$.
Thus $|G|=|H|=p^{6t}$, $\rk(G)=3$ and $\rk(H)=4$.
For these parameters we have $b=6t-3$, $D=3p^{2t}-2$ and $m=p^{\lfloor(6t-3)/2\rfloor}=p^{3t-2}$, so~\eqref{eq:family-bounds} implies
\begin{equation}\label{eq:uniform-bounds}
 |\A(G)|<2p^{6t(3p^{2t}-2)},\qquad |\A(H)|\ge2^{p^{3t-2}-1}.
\end{equation}

We first show that $p^{t-2}\ge18t\log_2 p$ for every prime $p$ and every integer $t\ge10$.
For every integer $p\ge2$, we have $\log_2 p\le p-1$ since $2^{p-1}\ge p$.
Since $(p-2)^2\ge0$, we also have $p^2\ge4(p-1)$.
For $t\ge4$,
\[
 p^{t-2}=p^2p^{t-4}\ge2^{t-2}(p-1)\ge2^{t-2}\log_2 p.
\]
For $t=10$, we have $2^{t-2}=256\ge180=18t$.
If $2^{t-2}\ge18t$, then $2^{t-1}\ge36t\ge18(t+1)$.
Thus $2^{t-2}\ge18t$ for all $t\ge10$, and consequently $p^{t-2}\ge18t\log_2 p$.

The lower bound for $\log_2(|\A(H)|/|\A(G)|)$ follows from \eqref{eq:uniform-bounds} and $p^{t-2}\ge18t\log_2 p$, since
\[
 \begin{aligned}
 \log_2\frac{|\A(H)|}{|\A(G)|}
 &>p^{3t-2}-2-6t(3p^{2t}-2)\log_2 p\\
 &=p^{2t}\bigl(p^{t-2}-18t\log_2 p\bigr)+12t\log_2 p-2\\
 &\ge12t\log_2 p-2.
 \end{aligned}
\]
Hence $|\A(H)|/|\A(G)|>p^{12t}/4>1$.
\end{proof}

The next construction allows equal ranks and covers every sufficiently large exponent $n$ in the common order $p^n$, including those for which $r\nmid n$.

\begin{proposition}\label{prop:all-orders}
Let $3\le r\le k$ be integers.
For $n\ge k+1$, let $n=ru+v$ with $0\le v<r$.
For each prime $p$, let
\[
 G_{p,n}=C_{p^u}^{\,r-v}\oplus C_{p^{u+1}}^{\,v},\qquad
 H_{p,n}=C_p^{\,k-1}\oplus C_{p^{\,n-k+1}},
\]
where $C_{p^{u+1}}^{\,0}$ denotes the trivial group.
Then $|G_{p,n}|=|H_{p,n}|=p^n$, $\rk(G_{p,n})=r$ and $\rk(H_{p,n})=k$.
For every $c>0$ there exists an integer $n_0=n_0(r,k,c)\ge k+1$ such that $|\A(H_{p,n})|>c|\A(G_{p,n})|$ for all $n\ge n_0$ and every prime $p$.
\end{proposition}

\begin{proof}
We first determine the orders and ranks of $G_{p,n}$ and $H_{p,n}$ from their direct sum decompositions.
Since $n\ge k+1>r$, we have $p^u=p^{\lfloor n/r\rfloor}\ge p$.
The decomposition $G_{p,n}=C_{p^u}^{r-v}\oplus C_{p^{u+1}}^v$ implies $|G_{p,n}|=p^{u(r-v)+(u+1)v}=p^n$.
For $H_{p,n}=C_p^{k-1}\oplus C_{p^{n-k+1}}$, we have $|H_{p,n}|=p^{k-1}p^{n-k+1}=p^n$.
The invariant factor decompositions imply $\rk(G_{p,n})=(r-v)+v=r$ and $\rk(H_{p,n})=(k-1)+1=k$.

For the upper bound on $|\A(G_{p,n})|$, let $h=\lceil n/r\rceil$, so that $\exp(G_{p,n})=p^h$.
By Lemma~\ref{lem:length}, every $S\in\A(G_{p,n})$ satisfies $|S|\le1+r(p^h-1)\le rp^h$.
By Lemma~\ref{lem:count} with $G=G_{p,n}$ and $D=rp^h$, we have $|\A(G_{p,n})|<2p^{nrp^h}$.

For the lower bound on $|\A(H_{p,n})|$, let $\langle e\rangle=C_{p^{n-k+1}}\le H_{p,n}$ and $b=\lfloor(n-k+1)/2\rfloor$.
Since $n\ge k+1$, we have $p^b\ge2$ and $p^{2b}\le\ord(e)=p^{n-k+1}$.
With $m=p^b$, both $m$ and $m(m+1)/2-1$ are strictly less than $m^2\le p^{n-k+1}$.
By Lemma~\ref{lem:cyclic}, $|\A(H_{p,n})|\ge2^{p^b-1}$.
Dividing by the upper bound for $|\A(G_{p,n})|$ yields
\begin{equation}\label{eq:all-orders-log}
 \log_2\frac{|\A(H_{p,n})|}{|\A(G_{p,n})|}
 >p^b-2-nr p^h\log_2 p.
\end{equation}

We finally show that $\log_2(|\A(H_{p,n})|/|\A(G_{p,n})|)>2^{b-1}-2$ for all sufficiently large $n$ and every prime $p$.
The definitions of $b$ and $h$ imply $b-h\ge n(1/2-1/r)-k/2-1$.
Since $1/2-1/r>0$ for $r\ge3$, we have $2^{b-h-1}\ge2nr$ for all sufficiently large $n$ with $r,k$ fixed.
For such $n$ and every prime $p$, the inequality $\log_2 p\le p$ implies
\[
 \frac{p^{b-h}}{\log_2 p}\ge p^{b-h-1}\ge2^{b-h-1}\ge2nr.
\]
It follows that $nr p^h\log_2 p\le p^b/2$.
By~\eqref{eq:all-orders-log}, $\log_2(|\A(H_{p,n})|/|\A(G_{p,n})|)>2^{b-1}-2$ for every prime $p$.
Since $b=\lfloor(n-k+1)/2\rfloor\to\infty$, for every $c>0$ there exists an integer $n_0=n_0(r,k,c)\ge k+1$ such that both $2^{b-h-1}\ge2nr$ and $2^{b-1}-2\ge\log_2 c$ hold for every $n\ge n_0$.
Thus $|\A(H_{p,n})|>c\,|\A(G_{p,n})|$ for every $n\ge n_0$ and every prime $p$.
\end{proof}

For $r\in\{1,2\}$, $k>r$ and $n\ge k+1$, consider the groups $G_{p,n},H_{p,n}$ defined by the formulas in Proposition~\ref{prop:all-orders}.
Let $b=\lfloor(n-k+1)/2\rfloor$ and $h=\lceil n/r\rceil$.
Then $\exp(G_{p,n})=p^h$, $p^b\ge2$ and $p^{2b}\le p^{n-k+1}$.
By Lemmas~\ref{lem:count}--\ref{lem:cyclic}, \eqref{eq:all-orders-log} holds for these ranks as well.
Since $r\le2$ and $k>r$, we have $b\le h$, so $p^b-2-nr p^h\log_2 p<0$.
Hence \eqref{eq:all-orders-log} does not determine whether $|\A(H_{p,n})|>|\A(G_{p,n})|$.

Theorem~\ref{thm:families} and Proposition~\ref{prop:all-orders} yield counterexamples of arbitrarily large order.
To find the smallest order at which Conjecture~\ref{con:rank} fails, we need only compare nonisomorphic abelian groups of the same order, since an isomorphism $G\to H$ induces a bijection $\A(G)\to\A(H)$.

\begin{remark}\label{rem:order-16}
The smallest order at which Conjecture~\ref{con:rank} fails is $16$.
The rank-two groups $G=C_4^2$ and $H=C_2\oplus C_8$ form the unique counterexample of order $16$ up to isomorphism.
Every pair of groups of order $16$ with $\rk(G)<\rk(H)$ satisfies $|\A(G)|>|\A(H)|$.
\end{remark}

\begin{proof}
For any finite abelian group $G$, let $\mathcal Z_\ell(G)$ be the set of zero-sum free sequences of length $\ell$ over $G$ and let $\Sigma_0(T)=\{\sigma(U):U\mid T\}$.
Starting with $\mathcal Z_0(G)=\{1\}$, we count by length using the equalities
\begin{equation}\label{eq:enumeration}
 \begin{aligned}
 \mathcal Z_{\ell+1}(G)&=\{Tg:T\in\mathcal Z_\ell(G),\ g\in G,\ -g\notin\Sigma_0(T)\},\\
 \{S\in\A(G):|S|=\ell+1\}&=\{T(-\sigma(T)):T\in\mathcal Z_\ell(G)\}.
 \end{aligned}
\end{equation}
For $T\in\mathcal Z_\ell(G)$, a nonempty zero-sum subsequence of $Tg$ must have the form $Ug$ with $U\mid T$ and $\sigma(U)=-g$.
The sequence $T(-\sigma(T))$ is minimal zero-sum since, in any decomposition into two nonempty zero-sum sequences, one of them would divide $T$.
Conversely, for $S\in\A(G)$ and $g\mid S$, the sequence $T=Sg^{-1}$ is zero-sum free and $g=-\sigma(T)$.
We count each multiplicity vector once in~\eqref{eq:enumeration} and stop at $\mathcal Z_{|G|}(G)=\varnothing$, since the partial sums of a zero-sum free sequence, including $0$, are distinct.

Formula~\eqref{eq:enumeration} yields $|\A(C_4^2)|=1107<1363=|\A(C_2\oplus C_8)|$ for the two abelian groups of order $16$ and rank two.
The remaining counts are $|\A(C_{16})|=2135$, $|\A(C_2^2\oplus C_4)|=698$ and $|\A(C_2^4)|=324$.
Thus $|G|=|H|=16$ and $\rk(G)<\rk(H)$ imply $|\A(G)|>|\A(H)|$.

By the classification of finite abelian groups, two nonisomorphic abelian groups of common order $n<16$ exist only for $n\in\{4,8,9,12\}$.
The values of $|\A(G)|$ in increasing order of rank are $7>5$ for $n=4$, $65>39>22$ for $n=8$, $119>69$ for $n=9$ and $367>253$ for $n=12$.
The value $|\A(C_2^3)|=22$ follows from~\eqref{eq:enumeration}, and the other counts in these four comparisons appear in~\cite[Tables~2 and~3]{fmpt08} along with those for $C_{16}$ and $C_4^2$.
Hence Conjecture~\ref{con:rank} holds for $|G|=|H|<16$.
\end{proof}

For $p=2$, $r=6$ and $k=7$, Proposition~\ref{prop:all-orders} ensures $|\A(G_{2,n})|<|\A(H_{2,n})|$ for all sufficiently large $n$.
The following count establishes this inequality at $n=13$.

\begin{remark}\label{rem:example}
For $G=C_4^5\oplus C_8$ and $H=C_2^6\oplus C_{128}$, we have $|G|=|H|=2^{13}$, $\rk(H)=\rk(G)+1$ and $|\A(G)|<|\A(H)|$.
\end{remark}

\begin{proof}
The invariant factors imply $|G|=|H|=2^{13}$ and $\rk(G)=6<7=\rk(H)$.
By Lemma~\ref{lem:length}, every $S\in\A(G)$ satisfies $|S|\le1+5(4-1)+(8-1)=23$.
For $g\mid S$, let $T=Sg^{-1}0^{23-|S|}$.
Since $Sg^{-1}$ is zero-sum free, $|T|=22$ and $S=T0^{-\mathsf v_0(T)}(-\sigma(T))$.
Counting the sequences of length $22$ over $G$ yields $|\A(G)|\le\binom{|G|+21}{22}=\binom{8213}{22}<2^{217}$.

For the lower bound on $|\A(H)|$, let $C_{128}=\langle e\rangle$ and let $\pi:H\to C_{128}$ be the projection, extended term by term to sequences.
For $T\in\F(H)$ with $\pi(T)=e^{64}(2e)^{18}(3e)^8$, every nonempty $U\mid T$ satisfies $\pi(\sigma(U))=je$ with $1\le j\le64+2\cdot18+3\cdot8=124$.
Thus $T$ is zero-sum free, and by~\eqref{eq:enumeration} we have $S=T(-\sigma(T))\in\A(H)$ with $\pi(-\sigma(T))=4e$.

Each such $S$ determines $e$ as the unique element of multiplicity $64$ in $\pi(S)$, and then $T=Su^{-1}$ for the unique term $u$ of $S$ with $\pi(u)=4e$.
Since $C_{128}$ has $64$ generators and each fiber of $\pi$ has size $64$, counting multisets in the fibers over $e,2e,3e$ yields
\[
 |\A(H)|\ge64\binom{127}{64}\binom{81}{18}\binom{71}{8}>2^{221}>|\A(G)|.\qedhere
\]
\end{proof}

By Remarks~\ref{rem:order-16} and~\ref{rem:example}, the smallest order of a counterexample with unequal ranks lies in $(16,2^{13}]$.
Its exact value remains unknown.

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No.~12371335).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}